\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Fidelity and trace distance from the rank of the signal}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How many copies of two unknown quantum states are needed to compare
them when most directions do not contribute to the answer? For root
fidelity let $r$ bound the rank of the product of their square roots.
For trace distance let it bound the rank of their difference.
For large $r$ and small additive error $t$, the optimal number of copies
per input at constant success probability is of order
$r^2/(t^2\log^2(2r)\max\{1,t^2\log^2(2r)\})$ in both problems.
The states themselves may have arbitrarily high rank.

A joint measurement adapts to unknown singular value tails.
Suppose each of several prescribed comparisons can be made on the same
input register with a common rank bound $r$. For any fixed $a>0$,
we can answer up to $r^a$ such questions simultaneously at the copy
cost of one, up to a factor depending on $a$. We make no running time claim.

\end{abstract}

\section{The common background can be arbitrarily large}
Split the space into three orthogonal blocks. The two states share
one block and each has a private block. Put half the mass on each
occupied block, with density matrices $A,B,C$ of trace one.
\[
\begin{array}{r|ccc}
 & \text{shared} & \text{private to }\rho & \text{private to }\sigma \\ \hline
 2\rho & A & B & 0\\
 2\sigma & A & 0 & C\\[2pt] \hline
 2(\rho-\sigma) & 0 & B & -C\\
 2\sqrt{\rho}\sqrt{\sigma} & A & 0 & 0
\end{array}
\]
Read the last two rows by columns. If $B$ and $C$ are pure, the
difference has rank two even when $A$ has rank one million.
If $A$ is pure, the overlap has rank one however large the private
ranks are. Can we pay just for the directions that survive without
first finding their support?

\begin{statementblock}{Theorem}{summary}{Copy complexity}

Put \(b(r,t)=r^2/[t^2\log^2(2r)\max\{1,t^2\log^2(2r)\}]\). With unrestricted measurements on copies of two unknown states, the worst-case cost per input of error \(t\) at constant success is of order \(b(r,t)\) for either of two promises. For root fidelity the product of the two square roots has rank at most \(r\). For trace distance the difference has rank at most \(r\). This holds for sufficiently large \(r\) and sufficiently small positive \(t\). The estimator need not know \(r\).

\end{statementblock}

\subsection{How the proof works}
A random purification~\cite{pstw} and a phase average convert overlap
into a difference. Compare the channel duality of Renes~\cite{renes}.
We combine the multiscale approximation of Chen, Gao and Wang~\cite{cgw}
with a polynomial filter that attenuates large directions without learning
a basis. The critical variance estimate retains the savings from averaging
over cycles even after this substitution. It uses a derivative identity
from spectrum estimation~\cite{bst}. We compare the result with the
mixed-state algorithms of Utsumi et al.~\cite{unwt} and the lower
bounds of Wang~\cite{wang}.

The variance is small even when the rank guess is wrong. This permits
reading several guesses on the same copies. The proof gives a direct
version of the total variance principle discussed in~\cite{gpstw}.
Updating a prior and applying the comparison
of Mishra, Lami and Wilde~\cite{mlw} to corrections then amplifies
the number of questions. Granha Jeronimo, Huang and Liu already
center each correction on earlier answers~\cite[Theorem~4.1]{ghl}.
Their later analysis~\cite[Theorem~3.1]{ghlthree} compares each
step with repeated measurements of an effect. Here a median of
separate estimates plays that role for nonlinear functions of the state.

\section{Two unknown states}\label{sec:1}

Let \(\rho,\sigma\) be finite-dimensional density matrices. Write \(\ell=\log(2r)\) and

\[ n_*(r,\varepsilon)=\frac{r^2}{\varepsilon^2\ell^2\max(1,\varepsilon^2\ell^2)}.\]

\begin{statementblock}{Theorem}{pair}{Two unknown inputs}

Each of the following quantities can be estimated with absolute error \(\varepsilon\) and success probability \(0.99\) on \(O(n_*)\) copies of each input, given the indicated positive integer bound.

\begin{itemize}
\tightlist
\item
  Root fidelity \(\|\sqrt\rho\sqrt\sigma\|_1\) when \(\operatorname{rank}(\sqrt\rho\sqrt\sigma)\le r\).
\item
  Trace distance \(\|\rho-\sigma\|_1/2\) when \(\operatorname{rank}(\rho-\sigma)\le r\).
\end{itemize}

\end{statementblock}

Here \(\|\cdot\|_1\) denotes trace norm. For sufficiently large \(r\) and every \(0<\varepsilon\le\varepsilon_0\) for an absolute constant \(\varepsilon_0\) the matching worst-case lower bounds already hold in dimension \(r\) by \href{https://arxiv.org/html/2608.02600v4}{Wang v4, Section 5, Theorems 5.14 and 5.18} even for known second state \(I/r\). For bounded \(r\) use pure states at angles \(\pi/4\) and \(\pi/4+5\varepsilon\) to a known pure state. Either target changes by more than \(2\varepsilon\) for small enough \(\varepsilon\), while the squared inner product on \(n\) copies is \(\cos^{2n}(5\varepsilon)\), forcing \(n=\Omega(1/\varepsilon^2)\) for constant distinguishing advantage. There is no time guarantee. Rank one for the difference is degenerate because its trace vanishes.

\href{https://arxiv.org/html/2609.30171v1}{Bakshi, Singh and Tan, Section 3} discuss the unknown-pair problem. We use \href{https://arxiv.org/html/2611.32530v1}{Chen, Gao and Wang (CGW), Theorem 1.1 and Proposition 2.6}. Their sharp trace distance algorithm treats bounded dimension or two bounded ranks. A bound on the rank of the signal can be much smaller. For example, the supports can share just one direction, with arbitrarily many mutually orthogonal private directions. Conversely, a large block common to both states cancels from their difference.

\href{https://arxiv.org/pdf/2509.03619v4\#page=45}{Utsumi, Nakata, Wang and Takagi, Section IX, Theorems 36 and 38} already use overlap rank. Their mixed-copy bounds include a term of order \(\widetilde O(r^2/\varepsilon^4)\) in overlap rank and a different bound of order \(\widetilde O(r_{\min}^2/\varepsilon^2)\) in the smaller input rank. Their implementation guarantees are useful when time matters. Our improvement is in copies under the overlap promise and in adaptation to a tail.

\subsection{A copy transformation that exchanges both spectra}\label{a-copy-transformation-that-exchanges-both-spectra}

Apply the \href{https://arxiv.org/html/2607.27117v1}{random purification channel, Pelecanos, Spilecki, Tang and Wright, Lemma 3.2} separately, with full auxiliary registers. The full-size statement extends to deficient rank by continuity of both the channel and the Haar average of purifications obtained from the positive square root. Conditionally this gives copies of two pure amplitudes \(A,B\), matrices of Hilbert-Schmidt norm one with \(AA^\dagger=\rho\), \(BB^\dagger=\sigma\). The singular values of \(A^\dagger B\) are those of \(\sqrt\rho\sqrt\sigma\) by polar decomposition.

From \(m\) copies of each prepare \(m\) copies of \((|0,A\rangle+e^{i\theta}|1,B\rangle)/\sqrt2\) averaged over one common uniform phase. Draw a binomial \((m,1/2)\) count. In a uniform coherent superposition of flag strings with that count, permute the two lists of required lengths into the indicated positions. Phase averaging kills exactly the terms between different counts. Discard the system registers. Up to transpose, the new state is the Gram matrix of \([A,e^{i\theta} B]/\sqrt2\). Flip the sign on flag one on half the copies. The two resulting states have trace distance equal to the desired fidelity, regardless of the shared phase. Each rank is at most the sum of input ranks. Thus CGW already suffices for two bounded ranks after this reduction. The harder case is low overlap with unbounded individual ranks.

In fact the transformation exchanges both singular lists in one experiment. Ignoring transposes and phase write \(V=[A,B]/\sqrt2\), \(G=V^\dagger V\) and \(Z=\operatorname{diag}(I,-I)\). Then

\[ s((G-ZGZ)/2)=\tfrac12(s(A^\dagger B)\sqcup s(A^\dagger B)),\qquad
 s(\sqrt G\sqrt{ZGZ})=s(V Z V^\dagger)=s((\rho-\sigma)/2).\]

Here \(s\) lists nonzero singular values, with multiplicity. The first identity follows by squaring the off-diagonal matrix and the second by polar decomposition. Compare the dual channel construction of \href{https://arxiv.org/abs/1701.05583}{Renes}. The operational point is that we can supply any requested split of \(m\) output copies from unknown input copies, with one common gauge. The reduction transfers arbitrary joint estimation losses on the two lists, with the stated duplication. It does not supply the unknown purification basis or an oracle for the inputs.

\subsection{One representation for both tasks}\label{one-representation-for-both-tasks}

In the fidelity problem use

\[ X=\tfrac12\operatorname{diag}(A^\dagger A,B^\dagger B),\qquad
 Y=\tfrac12\begin{pmatrix}0&A^\dagger B\\ B^\dagger A&0\end{pmatrix}.\]

In the distance problem take \(X=(\rho+\sigma)/2\), \(Y=(\rho-\sigma)/2\). In either case \(\operatorname{tr} X=1\), \(-X\preceq Y\preceq X\), \(\operatorname{rank}Y\le d=2r\), and we seek \(\operatorname{tr}|Y|\).

Let \(z\) collect the entries of \(A,B\). A real-valued polynomial \(P(z,\bar z)\) balanced separately in each input (same number of each amplitude and its conjugate in every monomial) has an unbiased observable of variance

\[ \sum_{j\ge1}\frac{\|\partial_z^j P\|_{\rm HS}^2}{j!n^j}.            \tag{1}\]

Here derivatives hold the conjugates fixed and the squared norm sums over ordered strings of coordinate indices. The copy counts are independent Poisson of mean \(n\), with truncation charged to failure. In symmetric Fock space replace each conjugate variable by creation divided by \(\sqrt n\) and each variable by annihilation divided by \(\sqrt n\), all creations to the left. The result is Hermitian on each finite sector and preserves both counts. Its first two moments on coherent amplitudes \(\sqrt n z\) equal its moments on the Poisson mixture since the sectors do not mix. Moving annihilations to the right in the square gives (1). Each contraction costs \(1/n\), choosing and pairing \(j\) positions gives the two ordered derivatives divided by \(j!\), and the zero-contraction term cancels the squared mean. The coherent eigenvector identity follows by expanding in number states. This computation is valid for polynomials by Poisson moment finiteness. In practice draw the counts first, abort above \(2n\) copies of either input and measure only the sampled finite sector. The untruncated analysis bounds the error probability on the retained event by coupling to a common pair of random purifications.

We can equivalently use conjugate derivatives since \(P\) is real. For fidelity vary \(A,B\) holding their adjoints fixed. For distance vary the adjoints instead. Each increment of \(X,Y\) then has a bounded number of terms \(L W R_0\) where \(W\) denotes a variable matrix slot, with the appropriate block selected. We have \(\|R_0\|\le1\), \(\|L\|_{\rm HS}\le C\) and \(LL^\dagger\preceq CX\). The last assertion follows block by block from the formulas. All polynomials used below are real trace expressions in \(X,Y\). Independent phase changes either fix both matrices or conjugate them simultaneously. Thus they are separately balanced. Their values are independent of the purification gauges.

\subsection{Filtering without learning a subspace}\label{filtering-without-learning-a-subspace}

For large \(r\) set \(M=\lceil\ell^3\rceil\), \(N=M^2\) and

\[ R=(I+MX)^{-1},\quad \eta=M/(1+M),\quad E=[\eta(I-X)]^N,\qquad
 Q=(I-E)R/(1-\eta^N).\]

This normalized geometric polynomial of degree \(N-1\) satisfies \(R\preceq Q\preceq I\). Hence \(Q=e^{-H}\) with \(H\succeq0\) and \(\operatorname{tr}H\le M\). Put \(X'=QXQ,\ Y'=QYQ\). These again satisfy the order constraints and trace upper bound.

\subsection{Which polynomial to measure}\label{which-polynomial-to-measure}

Let \(h_U=q_{\lceil U\rceil,2}\) be CGW\textquotesingle s even polynomial from Lemma 2.3 at width two. On \([-1,1]\) its error \(g(x)=|x|-h_U(x)\) satisfies

\[ |g(x)|\le C\min(|x|,1/U),\quad
 |xg'(x)|\le C/U\quad(x\ne0),\quad
 |h_U^{(k)}(x)|\le C^k U^{k-1}\quad(k\ge1).\]

This is their interior derivative estimate, with \(h_U(0)=0\) and bounded first derivative. Use the correction

\[ \operatorname{tr}h_S(Y)-\operatorname{tr}h_S(Y'),\quad S=C_0 M/\varepsilon.\]

Its error for \(\operatorname{tr}|Y|-\operatorname{tr}|Y'|\) is at most \(CM/S\). Indeed along \(e^{-sH}Ye^{-sH}\) rank is fixed, and the derivative of the trace of \(g\) is bounded by \(2\operatorname{tr}H\sup|xg'(x)|\) by cyclicity. Zero eigenvalues stay zero. This is the argument of CGW Lemma A.1. For \(\varepsilon\ell\le1\) estimate \(\operatorname{tr}|Y'|\) by \(\operatorname{tr}h_T(Y')\), with \(T=C_0 d/\varepsilon\), at cost \(Cd/T\) in bias. Take \(C_0\) large.

For \(\varepsilon\ell>1\) use CGW (13) with accuracy \(a=c\varepsilon\) for a small constant \(c\), evaluated at \((X',Y')\). We need the following precise version of their Proposition 2.6. Its parameter \(d\) can bound just the rank of \(Y'\). The degree is \(O(\sqrt d/a)\) and the error is at most \(a\). At order \(k\) its Taylor coefficient in the two increments is a sum of traces of words with \(k\) increment slots separated by contractions, with total absolute weight

\[ B_1\le C\ell/a^3,\qquad
 B_k\le (Cd/a^2)^k/[d a(2k)!]\quad(k\ge2).\]

Here is the rank modification. Their degree and separated Taylor bounds (Appendices B.3-B.5) use only spectral intervals, matrix products and the chosen degree parameters. Their dyadic compressions have rank at most \(d\) and norm \(O(b)\) at scale \(b=2^{-l}\). Thus the final residual still costs \(O(db)\). In their Appendix B.2 retain (66)-(67) for \(db\ge1\), since those weights sum to at most eight in any dimension by \(\operatorname{tr}X'\le1\). For \(db<1\) replace the dimension estimate after (67) by their Lemma 2.4 directly on the two successive compressed matrices. Their difference has rank at most \(2d\), so the error at that step is \(O(db/K_l)\) at width \(512b\) and degree \(K_l\ge C_1\sqrt{db}/a\). Summing the geometric tail and increasing \(C_1\) proves the assertion. The ambient dimension may be arbitrarily large.

\subsection{Cost of composing the polynomials}\label{cost-of-composing-the-polynomials}

For \(Z=X,Y\) the degree-\(m\) increment of \(QZQ\) is a sum of chains

\[ L_1 W L_2 W\cdots L_m W R_0,\qquad
 \|L_i\|_{\rm HS}\le1,\quad \|R_0\|\le1.\]

For \(m\ge2\) their total absolute weight is at most \((CN)^m\). Expand the two geometric polynomials and choose \(m\) positions among at most \(2N+1\). The scalar weights before expansion sum to one. Block choices and normalizations cost constants per slot.

For \(m=1\) the weight is \(O(1)\) and \(\|L_1\|\le C/\sqrt M\). Indeed \(Z=X^{1/2}D X^{1/2}\) for a contraction \(D\). Differentiate \(RZR\) using \(dR=-M R\,dX\,R\). The direct term has \(RL\) on the left. When differentiating the left \(R\), put the scalar \(M\) on the right since \(\|M RZR\|\le1\). When differentiating the right \(R\), the left factor is \(M RZR L=R\sqrt X D(M\sqrt X R L)\) and the last parenthesis is bounded since \(LL^\dagger\preceq CX\). In each case \(\|R\sqrt X\|\le1/\sqrt M\) and \(\|R\sqrt X\|_{\rm HS}\le1\). Differentiating the outer \(I-E\) terms costs \(O(N\eta^N)\) in unfiltered weight, allowing a further \(\sqrt M\) rescaling. These estimates do not assume commutation with \(Y\).

Let \(B_k\) denote the displayed Taylor weight in the coarse regime. For any single-variable approximant above use instead \(B_k=C^k U^{k-1}/k!\). We claim the contribution to (1) for either filtered trace is at most

\[ \sum_{k=1}^{K_*}\frac{C^k k! B_k^2}{(k-1)!\,n^k}
 \prod_{l=0}^{k-1}(1+l/M)
 \sum_{s=0}^{J_*-k}
 \left(\frac{C J_* N^4 M}{n}\right)^s,                  \tag{2}\]

where \(K_*\) is the outer degree and \(J_*=2NK_*\). For the unfiltered correction use just \(s=0\) and replace \(M\) in the product by one.

To prove (2), take a symmetric \(k\)-linear Taylor coefficient in the outputs \(X',Y'\). Feed its \(k\) slots chains of lengths \(m_i\ge1\) in disjoint input variables, of total length \(j=k+s\). Symmetrizing all \(j\) input slots at the end only decreases the Hilbert-Schmidt norm. A chain evaluated on all matrix units in its distinct slots has output covariance dominated by \(L_1L_1^\dagger\) on rows tensored with identity on columns. Each internal link contributes its squared Hilbert-Schmidt norm, and the right factor gives a transposed Gram contraction. One can expand chain choices for \(X'\) and \(Y'\) separately by linearity.

For a word of unit weight the polarized trace is an average over \(k!\) assignments, grouped by the \((k-1)!\) cyclic orders. Fix the type of increment and the chain in each slot before this averaging. Incompatible assignments contribute zero. Keep the full \(1/k!\) normalization even if only some assignments match. In the squared norm, use the covariance dominations before expanding this average. Pairing two assignments leaves one trace per cycle of their relative cyclic permutations, as in CGW (43)-(45). Indeed the column indices identify the succeeding rows through the intervening contractions, and following these identifications alternately in one word and backwards in the other closes precisely these cycles. Each row covariance occurs once. Use its trace norm at one index per cycle and operator norms at all others. At most \(s\) covariances lack the \(C/M\) bound. For a fixed first cycle, extend the sum over relative permutations to all permutations after taking absolute bounds. The squared norm is therefore at most

\[ \frac{C^k M^s}{(k-1)!}\prod_{l=0}^{k-1}(1+l/M).\]

The product counts permutations by inserting each successive index as a singleton or into an existing cycle. Choices of increments contribute at most an exponential factor.

For the single-variable polynomial we need the same estimate with no loss for separation into words. In an eigenbasis of the unperturbed argument the trace Taylor tensor is a diagonal multiplier times the average of cyclic permutations. Its multiplier is the simplex average of \(h_U^{(k)}\) on the selected eigenvalues divided by \(k!\), by \href{https://arxiv.org/html/2609.30171v1}{Bakshi, Singh and Tan, Lemma 7.7} or monomial expansion. This polynomial identity holds on signed spectra. The diagonal is symmetric and commutes with the permutation average. Put it on the unweighted side of the tensor and use its operator bound \(B_k\) before expanding the cycle sum. The same covariance estimate applies.

The total length of chains of length at least two is at most \(2s\). Thus their squared weight costs at most \(C^j N^{4s}\). Sum by triangle inequality over words, chain choices and compositions, using \(2^{O(j)}\) for the number of compositions and the loss in squaring the sum over \(k\). In (1) the Taylor coefficient costs \(j!/n^j\) since the derivative is \(j!\) times the symmetric coefficient. Use \(j!\le k! J_*^s\) to obtain (2).

\subsection{Summation}\label{summation}

Choose \(n=C_2 n_*\) with a sufficiently large constant. Uniformly in accuracy the inner ratio in (2) tends to zero since \(K_*=O(d/\varepsilon)\) and \(N,M\) are polylogarithmic. For the two corrections use \(1+l/M\le1+l\) to get \(O(S^{-2}(\exp(C S^2/n)-1))=O(1/n)\). In the fine regime the main sum is bounded by

\[ T^{-2}\sum_{k\ge1} k\left[\frac{C T^2(1+k/M)}{n k^2}\right]^k
 \le T^{-2}r^{1/2}.\]

In the coarse regime it is at most

\[ O(\ell^2/(n a^6))+
 (d a)^{-2}\sum_{k\ge2} k
 \left[\frac{C d^2(1+k/M)}{n a^4 k^4}\right]^k
 \le O(\ell^2/(n a^6))+(d a)^{-2}r^{1/2}.\]

Indeed both brackets have the form \((c\ell/k)^b(1+k/M)\) for \(b=2,4\) with arbitrarily small \(c\). Above \(4c\ell\) they are decreasing and bounded away from one. Below it maximize \(k\log(c\ell/k)\) and absorb the polynomial factors. Both answers are \(o(\varepsilon^2)\) since in the coarse regime \(1/\varepsilon<\ell\). Use the triangle inequality for standard deviations, Chebyshev\textquotesingle s inequality, Poisson tails and a constant rescaling of accuracy. For bounded \(r\) omit filtering and approximate directly with degree rounded up from \(C_0d/\varepsilon\), using the unfiltered estimate with \(n\) a sufficiently large multiple of \(1/\varepsilon^2\). This proves the two-state theorem.

\textbf{Limits.} This first construction uses a supplied rank parameter. A small observed number of large singular values alone gives no promise on the trace norm of the tail. The proof imports the multiscale coefficient estimates and existing lower bounds. The adaptive estimator below removes the rank input. The final section extends it to polynomially many questions.

\section{Arbitrarily long tails}\label{sec:2}

The same measurement makes sense for every pair of states, with an arbitrary tuning integer \(r\). Let \(s_i\) denote the decreasing singular values of the overlap or half difference respectively. With probability \(0.99\) the error is at most

\[ \varepsilon+C\sum_{i>r}s_i .\]

In particular the copy bound at accuracy of order \(\varepsilon\) needs only a rank-\(r\) approximation to the \textbf{signal} of trace error \(O(\varepsilon)\). There is no dimension or individual rank hypothesis.

Only the bias needs attention. In the fidelity representation \(Y\) duplicates each singular value at half size. All filtered singular values at each index are bounded by those of \(Y\), since the filters are contractions. Write \(u_i\) for the singular values of \(Y\). The fine approximation costs \(O(\min(|x|,1/T))\) per singular value. The correction bound already holds independently of rank.

For the coarse polynomial keep the early scales \(db\ge1\) unchanged. At later scales apply the scalar uniform error bound of CGW Lemma 2.3 index by index to the first \(d\) singular values, at cost \(O(db/K_l)\) as above. Their final residual still costs \(O(db_{\rm last})\). The tail requires care. Charging its mass again at every scale could lose a logarithm.

Fix \(i>d\). At scale \(l\) write \(x_l\) for its singular value after that filter, \(p_l=q_{K_l,512b}\) and \(\delta_l=512b/K_l\). The polynomial is even. For \(l\) from the first late scale \(h\) to the last \(J\) its contribution is

\[ \sum_{l=h}^J[p_l(x_{l-1})-p_l(x_l)]
 = p_h(x_{h-1})-p_J(x_J)+\sum_{l=h}^{J-1}(p_{l+1}-p_l)(x_l).\]

The endpoints and target cost \(O(u_i)\) since \(p_l(0)=0\) and \(|p_l'|\le1\). In the interior \(x_l\) is in the inner half of both approximation intervals by CGW Lemma 2.5. Their Lemma 2.3 gives

\[ |(p_{l+1}-p_l)(x_l)|\le C\min(\delta_l,u_i^2/\delta_l)\]

by uniform approximation and by the second derivative estimate at an even function vanishing at zero. Since \(\delta_l\) is comparable to a constant times \(2^{-l/2}\) throughout these late scales, the sum is \(O(u_i)\) by splitting at \(u_i\). This proves the bound. The estimate supplies no data-dependent certificate of the omitted mass.

\section{What a holder of the purification can predict}\label{sec:3}

An experimenter has copies of an unknown state \(\omega\). Someone else holds its purification. How well could they guess the outcome of a specified binary measurement with effects \((I\pm H)/2\) on one more copy? Here \(H\) is any known Hermitian contraction. Write \(D=\sqrt\omega H\sqrt\omega\). The answer is \((1+\|D\|_1)/2\). Indeed the difference of the two subnormalized states on the purifying register is \(D^\top\) up to isometry. The optimal test projects onto its positive eigenspace.

Without access to that register one can estimate this success probability to error \(\varepsilon+C\sum_{i>r}s_i(D)\) with \(O(n_*)\) copies and confidence \(0.99\). Apply the same proof to one random purification \(A\) with \(X=A^\dagger A\) and \(Y=A^\dagger H A\). The only extra check is the initial derivative bound \(A^\dagger H^2 A\preceq X\). The observable is balanced in one amplitude. The worst-case copy count is sharp up to constants. With \(\omega=(\rho\oplus\sigma)/2\) and \(H\) interchanging blocks, the trace norm is root fidelity, with doubled rank and unchanged total singular mass. One can sample \(\omega\) by a fair coin. For a rank-one lower example use a pure qubit and a fixed sign measurement away from zero bias, with nearby angles as above.

This also handles arbitrary known block couplings among any number of labelled sources by taking \(\omega=\bigoplus_i p_i\rho_i\). It costs one random source per input copy. No factor counting the sources enters the bound beyond the singular list of \(D\). Only the optimal success probability is estimated. The optimal measurement on the inaccessible system is not constructed.

\section{No rank information and many questions on the same copies}\label{sec:4}

\begin{statementblock}{Theorem}{oracle}{Adaptation and simultaneous estimation}

Given \(L\) copies per input, one measurement estimates either target without any rank information. With probability at least \(0.99\) its error is at most

\[ C\inf_{r\ge1}\left\{\psi_L(r)+\sum_{i>r}s_i\right\},
 \qquad
 \psi_L(r)=\frac{\min\{r/\sqrt L,\sqrt r/L^{1/4}\}}{\log(e^2r)}.\]

The same holds for the trace norm in the purification problem. More generally fix \(0<\gamma<1\) and an integer \(R\ge1\). Fix a common finite input register with all the copies needed for any one experiment, with the state on this register unknown. Take up to \(R^{2-\gamma}\) prescribed targets, each measurable separately as above on that supply. A single measurement on this register achieves these bounds simultaneously with the infimum restricted to \(r\ge R\) and constant depending on \(\gamma\). For example we may ask about many different binary measurements on the same state. There is no assumption of compatible observables.

\end{statementblock}

For an exact rank bound \(r\) the two branches of \(\psi_L\) simply invert the copy formula up to constants. Thus at a common rank bound \(R\) the worst-case copy order for the whole list is already necessary for one unrestricted target. The last section extends this to every fixed polynomial list length by using independent groups of copies.

\subsection{Concentration around the polynomial, even at the wrong rank}\label{concentration-around-the-polynomial-even-at-the-wrong-rank}

Take \(r=R,2R,4R,\ldots\) and set \(e_r=D\psi_L(r)\) for a large constant \(D\). Above a fixed small accuracy cutoff return zero deterministically, starting at the first such scale. Otherwise use the rank-\(r\) prescription with \(\varepsilon=e_r\) and Poisson mean \(\lfloor L/2\rfloor\). Clip the answer and its untruncated polynomial mean separately into \([0,1]\), and return zero on count overflow. Denote this output by \(U_r\), its clipped reference value by \(v_r\) and the target by \(z\). Uniformly in the actual singular list,

\[ |v_r-z|\le C(e_r+\textstyle\sum_{i>r}s_i),\qquad
 \mathbb E|U_r-v_r|^2\le c\,e_r^2 r^{-2+\gamma/2}.\]

Here \(c\) can be made arbitrarily small. At the deterministic scale set \(v_r=0\). The bias estimate follows from the tail argument. For the second estimate, \(L/n_*(r,e_r)\) is at least a constant times \(D^2\), by substitution in the two branches. In the variance sums replace \(r^{1/2}\) by \(r^{\gamma/4}\) by reducing the constants in the brackets. After division by \(e_r^2\), the fine prefactor is \(O(r^{-2})\). In the coarse regime \(1/e_r<\ell\), so the prefactor and the first-order term cost at most \(r^{-2}\) times fixed powers of \(\ell\). The same holds for the corrections. This leaves room for the stated exponent and any fixed small \(c\) at large \(r\). On the remaining finite range increase \(D\) using the unfiltered estimate for bounded ranks. Clipping contracts distances and overflow adds at most \(O(\exp(-c' L))\), absorbed since \(L\ge c'' D^2 r^2/(e_r^2\log^4(2r))\) at the active scales.

\subsection{Reading many concentrated answers}\label{reading-many-concentrated-answers}

We give the finite-dimensional argument to specify exactly how copies are reused. Compare the total variance method of \href{https://arxiv.org/html/2610.06781v1}{Pretty good shadow tomography, Section 2.4}. For each separate measurement with effects \(E_u\) and tolerance \(e\), attach a fresh pointer by the isometry

\[ w\longmapsto\sum_u\sqrt{E_u}\,w\otimes|u\rangle\]

followed by writing a unit vector \(g(u)\) in the pointer and undoing the first isometry via its unitary extension. Use fresh work registers each time. For \(u/e=k+t\), \(k\) integral and \(0\le t<1\), take \(g(u)=\cos(\pi t/2)|k\rangle+\sin(\pi t/2)|k+1\rangle\). It is Lipschitz with constant \(\pi/(2e)\) and has nonnegative coordinates. The clipped measurements have finite output sets since the copy numbers and finite-sector spectra are finite. All channels preceding the measurements are included in their effects.

Projecting the work register back onto its initial state and the pointer onto \(g(v)\) induces the positive contraction \(A=\sum_u\langle g(v),g(u)\rangle E_u\). These projections are for analysis only. On a purification \(w\) of the actual input, \(d=1-\langle w,Aw\rangle\le C\mathbb E|U-v|^2/e^2\). For the successive contractions put \(w_0=w\), \(w_j=A_jw_{j-1}\) and \(b=1-\operatorname{Re}\langle w,w_m\rangle\). Telescoping and Cauchy-Schwarz give

\[ b^2\le\left(\sum_j d_j\right)
 \sum_j\langle w_{j-1},(I-A_j)w_{j-1}\rangle
 \le\left(\sum_j d_j\right)(1-\|w_m\|^2)
 \le 2b\sum_j d_j.\]

The middle inequality uses \(A_j^2\preceq A_j\). Thus the ideal register projection succeeds with probability at least \(1-4\sum_j d_j\). Its range lies inside the event that all pointer readings, multiplied by their spacings, are within their tolerances of their respective centers. Summing the moment bounds over scales and targets costs at most \(C_\gamma c R^{-\gamma/2}\). Choose \(c\) small enough.

\subsection{Choosing the scale from the readings}\label{choosing-the-scale-from-the-readings}

For each target take the first reading that differs from every later reading at scale \(s\) by at most \(K e_s\), for a large absolute \(K\). The last always qualifies. For any comparator rank \(r\ge R\), round up on the grid and proceed until \(e_s\) covers the tail at \(r\) or until reaching the last scale. The tolerances increase by factors at most two and are nondecreasing even between grid points. Hence \(e_s\le 2(e_r+\sum_{i>r}s_i)\), also if the last scale was reached before \(r\). At this and all later scales the error is bounded by a constant times the corresponding tolerance, using the cutoff for the last one. Thus this reading qualifies. The selected one agrees with it within \(K e_s\). Taking the infimum proves the claim.

\section{Any fixed polynomial number of questions}\label{sec:5}

\begin{statementblock}{Theorem}{amplify}{Posterior amplification}

Let \(x\) index unknown states on a common finite-dimensional register. Suppose for each of finitely many coordinates \(i\) a separate measurement gives \(U_i\) with

\[ \mathbb E_x|U_i-v_i(x)|^2\le\delta_i e_i^2,\qquad
 0<e_i,\quad 0\le\delta_i\le1,\quad v_i(x)\in[0,1]\]

uniformly in \(x\). For any positive integer \(K\), on \(K(2K+1)\) independent copies of this register one joint measurement gives simultaneous errors at most \((2K+1)e_i\), except with probability at most \(C_K\sum_i\delta_i^K\).

\end{statementblock}

In particular, for any fixed \(a>0\) replace the list length in the adaptive theorem by \(R^a\) with a constant depending on \(a\). Indeed choose \(\gamma=1/2\) in the concentration estimate and \(K>a+1\). Split the copy supply into equal disjoint groups for the theorem, rounding down. This changes \(\psi_L\) by only a constant factor. If there are too few copies for even one per group the bound is trivial after enlarging the constant. The sum over scales and targets is at most \(C_K c^K R^{a-7K/4}\), made small by the original choice of \(D\). Apply the same scale selection with enlarged thresholds. This does not give a constant uniform in \(a\).

\subsection{Why change the prior?}\label{why-change-the-prior}

A measurement with small average squared error can make nearly all its mistakes on the same rare inputs. Repeating it need not fix those mistakes. Instead, after each batch update the prior and ask how far the old answer lies outside a widening interval. Good inputs then have zero correction, and an individual estimator can recognize them with very small mean square cost.

This signed correction and posterior recurrence already appear in \href{https://arxiv.org/html/2608.06345v1}{Granha Jeronimo, Huang and Liu, version 1, Theorem 4.1, (21)-(29)}. We use a median in place of a binomial comparator to work directly with arbitrary mean square guarantees, and keep an explicit running center.

Fix a finite prior. On a fresh batch of \(2K+1\) registers use the pretty good measurement for the current posterior. For any real label function \(f\), the mean squared difference between its true and returned values is at most twice the Bayes risk of any separate estimator. This is the square-root measurement comparison of \href{https://arxiv.org/abs/2505.20447}{Mishra, Lami and Wilde}, also discussed in \href{https://arxiv.org/html/2610.06781v1}{Grewal et al., Section 2.4}. Here is a proof. Write \(\sigma=\sum p_x\rho_x\) for the batch average, \(A=\sum p_x f(x)\rho_x\), \(B=\sum p_x f(x)^2\). The effects \(\sigma^{-1/2}p_x\rho_x\sigma^{-1/2}\) on the support give risk

\[ 2\left(B-\sum_{ij}|A_{ij}|^2/\sqrt{s_i s_j}\right)\]

in an eigenbasis with positive eigenvalues \(s_i\). For a competitor with first moment operator \(H\) the second moment dominates \(H^2\) by compression. Completing squares in \(B-2\operatorname{tr}(AH)+\operatorname{tr}(\sigma H^2)\) gives the lower bound \(B-\sum_{ij}2|A_{ij}|^2/(s_i+s_j)\). This proves the comparison simultaneously for all \(f\).

\subsection{Make mistakes on good inputs expensive to repeat}\label{make-mistakes-on-good-inputs-expensive-to-repeat}

Start each reported center \(y\) at zero. At stages \(t=1,3,\ldots,2K-1\), suppressing the coordinate index, put

\[ F(u)=\operatorname{sign}(u-y)(|u-y|-te)_+ .\]

On receiving a candidate label \(x'\) add \(F(v(x'))\) to \(y\) and update the posterior by the outcome likelihood. The true \(v\) differs from \(y+F(v)\) by at most \(te\) before the update.

To estimate \(F(v)\) separately, apply \(F\) to the median \(M\) of \(2K+1\) independent readings. Its squared error has expectation at most \((2K+1)\delta e^2\) by contraction. If \(|v-y|\le(t-1)e\), this error is at most \((|M-v|-e)_+^2\). For \(z\ge1\),

\[ \Pr(|M-v|>ze)\le 2^{2K+1}(\delta/z^2)^{K+1}\]

by independence. Integrating yields mean square cost \(O_K(\delta^{K+1}e^2)\) in this case.

Write \(q_j\) for the probability of error greater than \(je\) after \(j/2\) stages for even \(j\), including the original prior. The comparison conditional on the transcript, followed by Markov\textquotesingle s inequality and averaging, gives

\[ q_{t+1}\le C_K(\delta q_{t-1}+\delta^{K+1}).\]

Thus \(q_{2K}\le C'_K\delta^K\). Sum over coordinates. Clip and round the answers to fixed finite grids of spacing at most \(e_i\). For any finite set of inputs the minimax theorem gives a single measurement with the stated worst-case bound, since randomized measurements with those outputs form a compact convex set. Each input imposes a closed linear constraint on that same set of effects. The finite intersection property gives the result for the whole family.

\section*{AI use declaration}
The author directed the research. OpenAI coding agents drafted the text,
compared prior work and developed the proofs throughout, including the
variance estimate in Section~\ref{sec:1} and adaptation to unknown rank
in Section~\ref{sec:4}. A separate AI reader examined those arguments
and contributed to the extension to polynomially many questions in
Section~\ref{sec:5}. A further AI reader checked that extension. There
has been no external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}